\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Primitive Positivity and Frobenius Semisimplicity for Proper Morphisms},pdfauthor={Ma Yicen}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\id}{\mathrm{id}}

\title{Primitive Positivity and Frobenius Semisimplicity for Proper Morphisms\\[4pt]\large A conditional reduction of de Cataldo--Haines--Li Conjecture 5.4.1}
\author{Ma Yicen}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give an explicit conditional route from cohomological primitive-cycle
positivity to de Cataldo--Haines--Li's Frobenius semisimplicity conjecture
for proper morphisms over finite fields. A signed diagonal class on the
square of a smooth projective variety produces a positive rational
quadratic space on which a normalized square of Frobenius acts
isometrically. The resulting square-free annihilator implies semisimplicity
on the full cohomology. A proper alteration hypercover, weights, and the
known intersection-complex splitting and fiber criterion then give the
conjectural conclusion in every degree. The argument assumes the
primitive positivity assertion of Chen's preprint (Theorem 1.3);
its proof and upstream inputs are not verified here. The alteration
reduction of the original conjecture is due to its authors.
\end{abstract}
\noindent\textbf{Status.} AI-assisted conditional candidate argument;
not independently peer reviewed or formally verified. No priority
claim is made for the known reductions.
\section{The precise target and input}
Fix a finite field $k=\F_q$ of characteristic $p$, a prime $\ell\ne p$,
and an algebraic closure $\bar k$. Write cohomology over $\bar k$,
with $\Q_\ell$ coefficients unless otherwise specified. Frobenius on
geometric cohomology means geometric Frobenius. Its inverse would give
the same semisimplicity assertions.

For a proper morphism $a:X\to Y$ of $k$-varieties,
de Cataldo--Haines--Li \cite[Conjecture 5.4.1]{dchl} asks that
Frobenius at every closed point $y\in Y$ act semisimply on each group
\[
  \mathbb H^j(X_{\bar y},\IC_{\bar X}|_{X_{\bar y}}).
\]
Here the restriction is of the intersection complex of the source, not
the intersection complex of the fiber. We use the normalization of
\cite{dchl}, under which $\IC_X$ is the constant sheaf when $X$ is smooth;
an alternative perverse normalization only shifts degrees. Their
Theorem 2.1.1 relates this to the simultaneous semisimplicity and
Frobenius semisimplicity of the derived direct image, over the finite
ground field.

We isolate the exact additional input. For a smooth projective
geometrically integral $d$-fold $X/k$ and an ample divisor $h$ defined
over $k$, put $h_\times=p_1^*h+p_2^*h$.
\begin{hypothesis}[\(\mathrm H_\ell\)]
\label{hyp:H}
If $z\in\CH^d(X_{\bar k}\times X_{\bar k})_\Q$ has nonzero cycle
class $v=\cl_\ell(z)\in H^{2d}(\overline{X\times X},\Q_\ell(d))$
with $h_\times v=0$, then
\[
                   (-1)^d\deg(z^2)>0 .
\]
This is assumed for all such $k,X,h$.
\end{hypothesis}
It is the middle-degree product case of the cohomological Hodge
standard conjecture asserted in \cite[Theorem 1.3]{chen}. The general
assertion there uses a codimension-$r$ cohomologically primitive class
on a smooth projective $D$-fold, and the signed degree
$(-1)^r\deg(z^2h^{D-2r})$. Here $D=2d$ and $r=d$, so primitivity is exactly
annihilation by $h_\times$. No numerical-to-homological equivalence,
Lefschetz standard conjecture, or Tate cycle-class surjectivity is
assumed. We take this positivity as a hypothesis, not an established
theorem; in particular the proof in \cite{chen} and its upstream
comparison results are outside the scope of this note.

\begin{theorem}[Conditional]
\label{thm:main}
Assume \(\mathrm H_\ell\). Then geometric Frobenius acts semisimply
on the ordinary rational $\ell$-adic cohomology of every proper
variety over a finite field of characteristic $p$. Consequently
de Cataldo--Haines--Li Conjecture 5.4.1 holds for every proper morphism
of such varieties at this coefficient prime. In particular, their
two simultaneous semisimplicity properties of $Ra_*\IC_X$ follow.
\end{theorem}

\section{A positive orbit of the signed diagonal}
First let $X$ be smooth projective geometrically integral of dimension
$d$ over $k$. Put $H^i=H^i(X_{\bar k},\Q_\ell)$. Suppress Tate
twists in operator formulas; pairings on total middle classes retain
their twists. Let $L$ be cup product by $h$ and let $F$ be the $q$-power
Frobenius morphism of $X$. Then $F^*h=qh$, $\deg F=q^d$, and
$F^*L=qLF^*$.
By the algebraicity of the K\"unneth projectors over finite fields
\cite[Theorem 2]{km}, the operators
\[
 S|_{H^i}=(-1)^{\lfloor i/2\rfloor}\id,
 \qquad U|_{H^i}=q^{-i}(F^*)^2
\]
are induced by rational algebraic correspondences on $X$.
The sign changes in every step of degree two, whereas the powers of
$q$ cancel for $U$; explicitly, $SL=-LS$ and $UL=LU$.
For $x\in H^i$, $y\in H^{2d-i}$, the degree formula gives
\[
 \int_X Ux\cup Uy
 = q^{-2d}\int_X (F^2)^*(x\cup y)
 = \int_X x\cup y .
\]
Thus $U$ preserves the Poincar\'e pairing in all complementary degrees.

Write $D=\cl_\ell[\Delta_X]$, with its middle Tate twist, and put
\[
 v=(1\otimes S)D,\qquad T=1\otimes U .
\]
Both the degree-zero operators and all iterates preserve algebraicity
of middle classes. Since $(L_1-L_2)D=0$ by restriction to the diagonal,
\[
 (L_1+L_2)v=(1\otimes S)(L_1-L_2)D=0 .
\]
Since $T$ commutes with $L_1+L_2$, every $T^n v$, $n\ge 0$, is also
cohomologically primitive. On middle cohomology of the product,
$T$ preserves the cup-product pairing; this follows from the K\"unneth
formula and the complementary-degree pairing identity for $U$.

Let $W$ be the $\Q$-linear span of $\{T^n v:n\ge0\}$ as actual
cohomology classes. By (\(\mathrm H_\ell\)),
\[
 B(w,w')=(-1)^d\int_{X\times X} w\cup w'
\]
is rational valued and strictly positive on nonzero rational vectors
of $W$. Rationality is simply the intersection number of cycle
representatives. In particular it is independent of the choice of
representatives, because the pairing is computed in cohomology.

\begin{lemma}
\label{lem:gram}
The space $W$ is finite-dimensional over $\Q$ and its scalar extension
to $\Q_\ell$ embeds in middle cohomology. The extension of $B$ to
$\mathbb R$ is positive definite.
\end{lemma}
\begin{proof}
For any finite linearly independent rational list in $W$, its rational
Gram matrix is positive semidefinite over $\mathbb R$ by the density of
rational vectors. If it is singular, its rational kernel contains a
nonzero rational vector, contrary to strict positivity. Hence it is
invertible over both $\mathbb R$ and $\Q_\ell$. Pairing a putative
$\Q_\ell$-linear relation with the list then shows that its coefficients
vanish. Thus the size of every independent rational list is bounded
by the dimension of ambient middle cohomology. Taking a rational basis
gives the two remaining claims.
\end{proof}

\begin{proposition}
\label{prop:smooth}
Under \(\mathrm H_\ell\), geometric Frobenius acts semisimply on every
$H^i$ of $X$.
\end{proposition}
\begin{proof}
The restriction $T|_W$ is a rational isometry for $B$.
By Lemma~\ref{lem:gram}, its real extension is orthogonal and
diagonalizable over $\mathbb C$. Hence its rational minimal polynomial
$P$ is square-free, and $P(T)v=0$. Under the K\"unneth identification
of middle classes with degree-preserving endomorphisms, using the
first factor as input and the second as output via Poincar\'e duality,
the diagonal $D$ represents the identity. Acting on the second
factor acts by postcomposition. Consequently $P(T)v$ represents
$P(U)S$, and $P(U)S=0$. Since $S$ is invertible, $P(U)=0$.
The operator $U$ is therefore semisimple in every degree.

The pullback $F^*$ is invertible on $H^i$ because $F$ is finite of
nonzero degree, by the pushforward identity. On each $H^i$,
$(F^*)^2=q^iU$ is semisimple. For an invertible operator in
characteristic zero, semisimplicity of its square implies that of the
operator: a square-free annihilator $R$ of its square can be chosen
with $R(0)\ne0$, and $R(t^2)$ is square-free. This proves the claim.
\end{proof}
For a smooth projective scheme having several geometric components,
one may first extend the finite ground field until all components are
defined. The cohomology decomposes into the corresponding direct sum,
so some positive power of Frobenius is semisimple. The same
square-free-polynomial argument with $t^m$ in place of $t^2$ gives
semisimplicity for the original Frobenius. This covers every smooth
projective scheme required below.

\section{Ordinary cohomology of proper varieties}
Let $Z$ be proper over a finite field (replace by its reduction, if
necessary). Choose a proper hypercover $Z_\bullet\to Z$ with
smooth projective terms using alterations and Chow's lemma \cite{dejong}.
The matching objects at each stage are proper; proper surjections to
their components by smooth projective varieties allow the
construction over a finite field. Proper cohomological descent
gives the equivariant first-quadrant spectral sequence
\[
 E_1^{a,b}=H^b(Z_{a,\bar k},\Q_\ell)
 \ \Longrightarrow\ H^{a+b}(Z_{\bar k},\Q_\ell).
\]
Every $E_1^{a,b}$ is semisimple by Proposition~\ref{prop:smooth}
and is pure of weight $b$ by Deligne's purity theorem \cite{weil2}.
The first differential is Frobenius-equivariant within each weight
row. Thus taking kernels and quotients retains semisimplicity and
purity on $E_2^{a,b}$.

For $r\ge 2$, the differential has target $E_r^{a+r,b-r+1}$.
The respective weights $b$ and $b-r+1$ are unequal. Since
eigenvalues of unequal weights cannot coincide, an equivariant map
between such terms vanishes. Induction on $r$ shows that the sequence
degenerates at $E_2$ as a spectral sequence of Galois modules.
For each $n$, the abutment has a finite Frobenius-stable filtration
whose graded pieces are $E_2^{a,n-a}$, semisimple and of pairwise
different weights as $a$ varies. This filtration splits as Frobenius
modules: after scalar extension to $\overline{\Q}_\ell$, each
eigenvalue can occur in at most one graded piece. Its generalized
eigenspace maps isomorphically to that piece's eigenspace, so
Frobenius acts on it by a scalar. Hence the abutment is semisimple
over $\overline{\Q}_\ell$ and over $\Q_\ell$.

This last splitting is necessary: an arbitrary extension of
semisimple Frobenius modules need not be semisimple in equal weights.
The properness restriction is likewise essential to this argument's
use of smooth proper terms and their pure cohomology. No statement
about arbitrary compactly supported or nonproper cohomology is asserted.

\section{The intersection-complex fiber reduction}
Fix $a:X\to Y$ proper and $y\in Y$ closed. First suppose $X$ integral,
and choose a proper surjective generically finite alteration
$g:X'\to X$ with $X'$ smooth, over the ground field (permitting
a constant-field extension in the alteration domain). Theorem 2.1.2
of \cite{dchl} gives $\IC_X$ as a derived direct summand of
$Rg_*\IC_{X'}=Rg_*\Q_\ell$ in their normalization. This assertion
does not use the conjectural semisimplicity conclusion.
Applying $Ra_*$ and then taking the geometric stalk at $y$ gives,
by proper base change, a Frobenius-equivariant direct summand
\[
 \mathbb H^j(X_{\bar y},\IC_{\bar X}|_{X_{\bar y}})
 \quad\text{of}\quad
 H^j(X'_{\bar y},\Q_\ell).
\]
Here $X'_y$ is proper over the finite residue field $k(y)$, since
$a\circ g$ is proper. Section 3 applies to the ordinary cohomology
of this fiber, irrespective of its singularities. The direct summand
is semisimple. For reducible $X$, the intersection complex decomposes
as the direct sum of the intersection complexes of its irreducible
components extended by their closed embeddings; apply the same
argument componentwise. Scalar extension to the coefficient field
used in \cite{dchl} does not change semisimplicity.

The required assertion therefore holds for all $y$. Theorem 2.1.1
of \cite{dchl}, applied to the intersection complex (pure and
geometrically semisimple), gives the two claimed properties of
$Ra_*\IC_X$. This completes the proof of Theorem~\ref{thm:main}.
The authors of \cite{dchl} already describe the alteration and
splitting implication in Section 5.4. Our note details a route to
its ordinary-cohomology premise from the specific positivity
hypothesis, rather than asserting a new splitting theorem.

\section*{Scope and disclosure}
The only conjectural input used here is \(\mathrm H_\ell\). In
particular no additional monodromy, numerical standard conjecture,
or integral comparison hypothesis is invoked. That input is itself
a major open-status assertion whose proof is not verified in this
note. This is a conditional reduction, not an unconditional
resolution, and does not address arbitrary simple perverse sheaves
in \cite[Questions 5.4.2]{dchl} or integral and torsion coefficients.
The text was prepared with AI assistance and has not undergone
external mathematical refereeing or formal verification.

\end{document}